\documentclass[11pt]{article}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.08in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Concavity of the escape speed of continuous-time random walks on Coxeter groups}}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Pf}{\mathcal P_f(W)}
\newcommand{\symd}{\mathbin{\triangle}}
\title{Concavity of the escape speed of continuous-time\\ random walks on Coxeter groups}
\author{Siyuan Li}
\date{20 December 2026}
\begin{document}
\maketitle

\begin{abstract}
The escape speed of a continuous-time random walk on a Coxeter group
is jointly concave in the positive rates assigned to its finitely many
standard generators. This answers Question~2.41 of Lyons and White.
The result follows by combining the embedding of Bo\.zejko,
Januszkiewicz and Spatzier with the limit formula of Erschler and Ozawa.
We give a self-contained proof based on the change in mean distance
between two independent samples when one is translated by a generator.
Each sampling law of finite support gives a linear upper bound on the
speed. Ces\`aro averages of the distributions of the discrete jump
chain make the bounds arbitrarily sharp.
A Hilbert space formulation gives real analyticity and a criterion for
equality in the concavity inequality.
\end{abstract}

\section{The question}

Let $(W,S)$ be a Coxeter system with $S$ finite. The presentation has
relations $s^2=e$ and $(su)^{m_{su}}=e$ for distinct $s,u\in S$ with
$m_{su}<\infty$, where $m_{su}=m_{us}\in\{2,3,\ldots\}\cup\{\infty\}$.
Write $\ell$ for word length in $S$ and $d(x,y)=\ell(x^{-1}y)$.
Given $r\in(0,\infty)^S$, start $Z_t$ at $e$ and let it jump from $w$
to $ws$ at rate $r_s$. The distance gives weight one to every edge.

Lyons and White proved that increasing any of the rates cannot
decrease the escape speed \cite[Theorem~1.1, p.~1113]{LW}.
What happens if we superpose two independent families of Poisson clocks,
of rates $r$ and $q$, and run a single walk with both? The resulting
rates are $r+q$. Is the speed at least the sum of the two speeds?
Since scaling all rates by the same factor just rescales time, this
is precisely the concavity question of Lyons and White
\cite[Question~2.41, p.~1128]{LW}.

\begin{theorem}\label{thm:main}
For every such system the limit
\[
  \sigma(r)=\lim_{t\to\infty}\frac{\E_r\ell(Z_t)}{t}
\]
exists. For all $r,q\in(0,\infty)^S$ and $0\le\lambda\le1$,
\[
  \sigma(\lambda r+(1-\lambda)q)
    \ge \lambda\sigma(r)+(1-\lambda)\sigma(q).
\]
\end{theorem}

Take two independent samples from a fixed law of finite support on
$W$. How much does their mean distance change if we multiply one
of them on the left by $s$?
Weighting these changes by the rates gives a linear upper bound on the
speed. Section~\ref{sec:finite} shows that the infimum of these bounds
is exact. Two results predating the question \cite{BJS,EO} give a
second proof in Section~\ref{sec:prior}, where the same changes in
distance become squared displacements in a Hilbert space. This
interpretation also yields the results of Section~\ref{sec:analytic}.

If $S$ is empty, $W=\{e\}$ and the
speed is identically zero, so we assume $S\ne\varnothing$ below.

\section{A proof by finite sums}\label{sec:finite}

Let $\Pf$ be the set of probability measures of finite support on $W$.
For $\mu,\nu\in\Pf$, write $\mu*\nu$ for the law of $UV$, where
$U,V$ are independent with laws $\mu,\nu$, respectively. Put
\[
   L(\mu,\nu)=\E d(U,V),\qquad
   D_s(\mu)=L(\mu,\delta_s*\mu)-L(\mu,\mu).
\]
Thus $D_s(\mu)$ is the mean change when we replace $V$ by $sV$,
where $U$ and $V$ are independent with common law $\mu$. We will prove
\begin{equation}\label{eq:finite}
   \sigma(r)=\inf_{\mu\in\Pf}\sum_{s\in S}r_sD_s(\mu).
\end{equation}

For $\mu=\delta_e$ the bound is just the total jump rate. To improve
it we must account for cancellations. The identity
$d(U,sV)=\ell(U^{-1}sV)$ puts the extra letter between two random
words, where it can cancel with letters on either side.

\subsection*{Counting walls}
Let $\mathcal T=\{gsg^{-1}\mid g\in W,\ s\in S\}$ be the set of
reflections. Label the edge from $w$ to $ws$ by $wsw^{-1}$. Edges with
the same label form a wall. We will show that the walls crossed an
odd number of times on a path from $e$ to $g$ depend only on $g$,
and that their number is $\ell(g)$.

Write $\symd$ for symmetric difference. On finite subsets
of $\mathcal T$ consider the maps
\[
   A_s(E)=\{s\}\symd sEs^{-1}.
\]
For a word $s_1\cdots s_n$ put $w_0=e$, $w_i=s_1\cdots s_i$ and
$t_i=w_{i-1}s_iw_{i-1}^{-1}$. Since conjugation preserves symmetric
difference, induction gives
\[
  A_{s_1}\cdots A_{s_n}(E)
    =\{t_1\}\symd\cdots\symd\{t_n\}\symd w_n E w_n^{-1}.
\]
Each $A_s$ is an involution. For the relator $(su)^m$, where
$m=m_{su}<\infty$, put $z=su$. The identity $sz^{-1}=zs$ gives
\[
 t_{2k+1}=z^ksz^{-k}=z^{2k}s,\qquad
 t_{2k+2}=z^k(sus)z^{-k}=z^{2k+1}s\qquad(0\le k<m).
\]
Thus $t_{i+m}=t_i$ for $1\le i\le m$ since $z^m=e$.
The toggles cancel in pairs, and the final conjugation is trivial.
This proves that the maps define an action of $W$, written $g\mapsto A_g$.
Thus $I(g)=A_g(\varnothing)$ records precisely the labels occurring
an odd number of times, and
\[
  I(gh)=I(g)\symd gI(h)g^{-1}.
\]

In a shortest word the $t_i$ are distinct. Indeed, if $t_i=t_j$
with $i<j$, write the word as $a\,s_i\,c\,s_j\,d'$.
Cancelling conjugation by the prefix $a$ yields
$s_i=s_i c s_j c^{-1}s_i$, so $s_i c s_j=c$.
Deleting the two indicated letters shortens the word without changing
its value. Consequently $|I(g)|=\ell(g)$. Taking $g=x$ and $h=x^{-1}y$
in the action identity now gives
\[
   d(x,y)=|I(x)\symd I(y)|.
\]

For $t\in\mathcal T$ put $a_t=\Pr(t\in I(U))$ and
$b_t=\Pr(t\in I(V))$. The contribution of $t$ to $L(\mu,\nu)$ is
$a_t(1-b_t)+b_t(1-a_t)$. Hence
\begin{equation}\label{eq:cnd}
  2L(\mu,\nu)-L(\mu,\mu)-L(\nu,\nu)
     =2\sum_{t\in\mathcal T}(a_t-b_t)^2\ge0 .
\end{equation}
Only the finitely many reflections in the sets $I(x)$ for $x$ in
either support can contribute.

\subsection*{Doubling the number of steps}
We shall insert $n$ letters on the left of each sample independently.
By \eqref{eq:cnd} the change in mean distance is at most twice that
from inserting $n$ letters on just one side. Reversing one block
will turn the two blocks into a single block of length $2n$.

Let $p$ be a probability law on $S$. Write $p^n$ for its $n$-fold
convolution power, with $p^0=\delta_e$, and $X_n$ for the product of
$n$ independent letters with law $p$. Set
\[
 F_n=\E\ell(X_n),\qquad
 Q_n(\mu)=L(\mu,p^n*\mu)-L(\mu,\mu).
\]
We have $F_{a+b}\le F_a+F_b$ by the triangle inequality and $0\le F_b\le b$.
For fixed $a\ge1$, writing $n=ka+b$ with $0\le b<a$ gives
$F_n/n\le F_a/a+a/n$ for $n\ge1$. Thus
\[
   \alpha(p)=\lim_{n\to\infty}F_n/n=\inf_{a\ge1}F_a/a .
\]

Fix $\mu\in\Pf$ and set $\nu=p^n*\mu$. Let $X,Y$ have law $p^n$ and
$U,V$ have law $\mu$, all four independent. Reversing the letters
shows that $X^{-1}$ has law $p^n$, since each letter is an involution.
Thus $X^{-1}Y$ has law $p^{2n}$. By left invariance,
\[
 L(\nu,\nu)=\E d(XU,YV)=\E d(U,X^{-1}YV)=L(\mu,p^{2n}*\mu).
\]
Substituting in \eqref{eq:cnd} gives $Q_{2n}(\mu)\le2Q_n(\mu)$.
The initial samples cost only a bounded error, independent of $n$.
Indeed, $\ell(X)\le\ell(U)+d(U,XV)+\ell(V)$ and
$L(\mu,\mu)\le2\E\ell(U)$. We obtain
\[
   F_{2^k}\le Q_{2^k}(\mu)+4\E\ell(U)
             \le 2^k Q_1(\mu)+4\E\ell(U).
\]
Division by $2^k$ and passage to the limit yield $\alpha(p)\le Q_1(\mu)$.

\subsection*{Sharpness by averaging}
We want the effect of inserting one letter to average out to the
speed per step. Choose the number of steps uniformly from $0$ to
$a-1$, so that taking one more step shifts the averaging interval
by one. This gives, for $a\ge1$, the law
$\mu_a=a^{-1}\sum_{j=0}^{a-1}p^j$.
The same reversal argument gives $L(p^k,p^j)=F_{k+j}$.
Summing first over $j$ and then using subadditivity, we find
\begin{align*}
 Q_1(\mu_a)
   &=\frac1{a^2}\sum_{k=0}^{a-1}\sum_{j=0}^{a-1}
                       (F_{k+j+1}-F_{k+j})\\
   &=\frac1{a^2}\sum_{k=0}^{a-1}(F_{k+a}-F_k)
     \le\frac{F_a}{a}.
\end{align*}
Thus $\alpha(p)\le Q_1(\mu_a)\le F_a/a$, and the two ends have
the same limit. This proves
\begin{equation}\label{eq:discrete}
 \alpha(p)=\inf_{\mu\in\Pf} Q_1(\mu)
          =\inf_{\mu\in\Pf}\sum_{s\in S}p(s)D_s(\mu).
\end{equation}

\subsection*{Returning to continuous time}
Write $R=\sum_s r_s$. For any $c\ge R$ use independent increments with law
\[
   p_c=(1-R/c)\delta_e+\sum_{s\in S}(r_s/c)\delta_s .
\]
Let $Y_n$ be their ordered product, starting at $e$, and let $N_t$ be
an independent Poisson process of rate $c$. Marking each tick by its
increment gives rate $r_s$ for the mark $s$, and the mark $e$ leaves
the position unchanged. Hence $Y_{N_t}$ has the law of $Z_t$.

If $a_n=\E\ell(Y_n)$ and $a_n/n\to\beta$, then for every
$\varepsilon>0$ some finite $K$ satisfies
$|a_n-n\beta|\le\varepsilon n+K$ for all $n\ge0$. Since $\E N_t=ct$,
\begin{equation}\label{eq:clock}
 \left|\frac{\E_r\ell(Z_t)}t-c\beta\right|
   \le \frac{\E|a_{N_t}-N_t\beta|}{t}
   \le c\varepsilon+K/t .
\end{equation}
Letting $t\to\infty$ and then $\varepsilon\downarrow0$ gives
$\sigma(r)=c\beta$. With $c=R$, \eqref{eq:discrete} applies to $p_R$
and proves \eqref{eq:finite}. For every fixed $\mu$ the sum there is
linear in $r$. Its value at $\lambda r+(1-\lambda)q$ is therefore at
least $\lambda\sigma(r)+(1-\lambda)\sigma(q)$. Taking the infimum over
$\mu$ proves Theorem~\ref{thm:main}.

\section{Deduction from earlier results}\label{sec:prior}

The embedding in \cite{BJS} turns word length into a squared norm.
The limit formula in \cite{EO} then turns the speed into the squared
distance from a fixed vector to a fixed linear subspace. Only the
inner product varies with the rates.

\paragraph{The length cocycle.}
In the Coxeter complex let $C$ be the standard chamber.
The chambers $gC$ have neighbors $gsC$ for $s\in S$, so the chamber
distance from $C$ to $gC$ is $\ell(g)$. Let $\mathcal R$ be the set
of all roots (the two half-spaces for each wall) and $H=\ell^2(\mathcal R;\mathbb R)$. Define
\[
   (\pi(g)f)(B)=f(g^{-1}B),\qquad
   b(g)(B)=\frac{\mathbf 1_B(gC)-\mathbf 1_B(C)}{\sqrt{2}}
   \quad (B\in\mathcal R).
\]
Bo\.zejko, Januszkiewicz and Spatzier \cite[\S2, p.~64]{BJS}
show that this difference has finite support. The individual
indicator vectors need not be square summable. Their
displayed distance formula counts both roots of each separating wall,
so the unscaled squared norm is twice the chamber distance. This
construction applies to finite and infinite Coxeter systems alike.
The permutation action is orthogonal, and inserting $\mathbf 1_B(gC)$
in the difference defining $b(gh)$ gives
\begin{equation}\label{eq:cocycle}
    b(gh)=b(g)+\pi(g)b(h),\qquad \|b(g)\|^2=\ell(g).
\end{equation}

\paragraph{The harmonic projection.}
We take $c>R$ so that the walk can stay put at a tick, as required
by the convention of Erschler and Ozawa \cite[p.~555]{EO}. The discrete
group $W$ is locally compact and compactly generated, with counting
measure as Haar measure. The finite symmetric set $Q=\{e\}\cup S$
is an open generating neighborhood of $e$. The law $p_c$ is symmetric
and has density bounded below by a positive constant on $Q$, including
the holding probability $1-R/c>0$ at $e$. All word length moments
are finite. Continuity of the representation and cocycle is automatic.

In the real Hilbert space of $1$-cocycles with the $L^2(p_c)$ inner
product, put
\[
 B^1=\{g\mapsto v-\pi(g)v\mid v\in H\}.
\]
For the definitions and the splitting
$\overline{B^1}\oplus(B^1)^\perp$, see
\cite[pp.~556--557 and Lemma~2.1 with the discussion on pp.~560--561]{EO}.
By \cite[Lemma~2.2, p.~562]{EO} the product walk with increments $p_c$
satisfies
\begin{align*}
 \lim_{n\to\infty}\frac{\E\ell(Y_n)}{n}
   &=\lim_{n\to\infty}\frac{\E\|b(Y_n)\|^2}{n}
     =\|P_{(B^1)^\perp}b\|_{L^2(p_c)}^2 \\
   &=\inf_{v\in H}\sum_{g\in Q}p_c(g)\|b(g)+\pi(g)v-v\|^2 .
\end{align*}
Indeed, the distance to $\overline{B^1}$ equals the distance to $B^1$.
The term at $e$ vanishes. Applying \eqref{eq:clock} yields
\begin{equation}\label{eq:hilbert}
   \sigma(r)=\inf_{v\in H}\sum_{s\in S}r_s\|b(s)+\pi(s)v-v\|^2 .
\end{equation}
The data $H,\pi,b$ are independent of $r$, so this proves concavity
by the same infimum argument.

\paragraph{A direct link between the formulas.}
We can also derive \eqref{eq:hilbert} from Section~\ref{sec:finite}
without appealing to either external result. The vector corresponding
to a sampling law will be the mean of its image in $H$. On $H=\ell^2(\mathcal T;\mathbb R)$
the wall action extends to affine isometries $T_g$ by permuting
coordinates by conjugation and then replacing $x_t$ by $1-x_t$ for
$t\in I(g)$. The identity for $I(gh)$ proves $T_gT_h=T_{gh}$,
since two replacements at a coordinate cancel. Thus
$T_gv=b(g)+\pi(g)v$ with $b(g)=\mathbf 1_{I(g)}$ and $\pi(g)$ a
signed permutation. This gives \eqref{eq:cocycle} again.

For any realization of \eqref{eq:cocycle} put $T_gv=b(g)+\pi(g)v$,
so $d(x,y)=\|b(x)-b(y)\|^2$. If $v_\mu=\E b(U)$ for $U$ of law
$\mu$, then
\[
    D_s(\mu)=\|T_sv_\mu-v_\mu\|^2.
\]
Indeed, for an independent copy $V$ of $U$, the mean squared distance
between $b(U)$ and $T_s b(V)$ equals the squared distance of their
means plus twice $\E\|b(U)-v_\mu\|^2$. The latter term is $L(\mu,\mu)$.
Thus the infimum in \eqref{eq:hilbert} is at most $\sigma(r)$.

Conversely, for the walk with law $p_R$ and any $v\in H$, put
$G_n=\E\|T_{X_n}v-v\|^2$. For independent $X,Y$ with law $p_R^n$,
\[
 G_{2n}=\E\|T_Xv-T_Yv\|^2
       =2G_n-2\|\E(T_Xv-v)\|^2\le2G_n,
\]
using the law of $X^{-1}Y$ and expanding the square.
The triangle inequality gives $\|b(g)\|\le\|T_gv-v\|+2\|v\|$,
hence $\sqrt{F_n}\le\sqrt{G_n}+2\|v\|$ by the $L^2$ triangle inequality.
Taking $n=2^k$, dividing by $\sqrt n$ and passing to the limit gives
$\alpha(p_R)\le G_1$. Multiplication by $R$ proves the other inequality
in \eqref{eq:hilbert}.

\section{Analyticity and equality}\label{sec:analytic}

To study equality we need a minimizer. We can avoid assuming
that a vector $v$ attains the infimum in \eqref{eq:hilbert} by
minimizing over the closure of the set of displacement vectors.

Fix a realization of \eqref{eq:cocycle}. In the Hilbert direct sum
$H^S$ with its usual inner product, set
\[
  u=(b(s))_{s\in S},\qquad
  M=\overline{\{(v-\pi(s)v)_{s\in S}\mid v\in H\}} .
\]
Write $(W_rx)_s=r_s x_s$ and $\|x\|_r^2=\langle W_rx,x\rangle$.
These norms are equivalent to the usual norm since $S$ is finite and
the rates are positive. Thus $M$ is a fixed closed subspace. Let $h_r$ be the point of
$u-M$ nearest to zero in the weighted norm. By \eqref{eq:hilbert},
\[
   \sigma(r)=\min_{x\in u-M}\|x\|_r^2=\|h_r\|_r^2.
\]

\begin{proposition}
The speed is real analytic on $(0,\infty)^S$. For $0<\lambda<1$,
equality in Theorem~\ref{thm:main} holds exactly when $h_r=h_q$.
\end{proposition}
\begin{proof}
Let $P$ be the ordinary orthogonal projection onto $M$.
The compression $A_r=PW_r|_M$ is self-adjoint on $M$ and satisfies
$A_r\ge(\min_s r_s)I_M$. Hence it is invertible with bounded inverse,
since its range is closed and its orthogonal complement is the kernel.
The condition $PW_rh_r=0$ gives
\[
    h_r=u-A_r^{-1}PW_ru .
\]
The dependence of $A_r$ on $r$ is linear. Near any fixed $r$,
$(A_r+A_\delta)^{-1}=\sum_{j\ge0}(-A_r^{-1}A_\delta)^j A_r^{-1}$
when $\|A_r^{-1}A_\delta\|<1$, with $A_\delta$ defined by linearity.
This proves real analyticity of $h_r$ and hence of $\sigma(r)$.

Put $m=\lambda r+(1-\lambda)q$. Since $h_m-h_r\in M$ and $h_r$
is $r$-orthogonal to $M$, the Pythagorean identity gives
$\|h_m\|_r^2=\sigma(r)+\|h_m-h_r\|_r^2$. Combining this with the
identity for $q$ gives
\[
 \sigma(m)-\lambda\sigma(r)-(1-\lambda)\sigma(q)
   =\lambda\|h_m-h_r\|_r^2+(1-\lambda)\|h_m-h_q\|_q^2 .
\]
A zero gap forces both residuals to equal $h_m$. Conversely, a common
residual for $r$ and $q$ is also $m$-orthogonal to $M$, so it equals
$h_m$ by uniqueness.
\end{proof}

\section*{Formalization and disclosure}
The accompanying Lean~4 project proves Theorem~\ref{thm:main} by
the finite-sum method of Section~\ref{sec:finite}. It uses the
Poisson mixture of convolution powers as the definition of the
continuous-time mean and verifies the jump intensities, convergence of
the series, the speed limit, the variational formula and joint
concavity. The Hilbert space argument, analyticity and the equality
criterion in Sections~\ref{sec:prior} and~\ref{sec:analytic}
are given as written proofs only.

Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the mathematical arguments,
wrote the manuscript and the Lean code, and carried out the internal
reviews in separate sessions. There has been no independent human
verification.

\end{document}